%% file: blocks.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,booktabs}
\definecolor{ink}{HTML}{194560}
\definecolor{rust}{HTML}{974626}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Liouville correlations in blocks of Farey fractions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\Q}{\mathbb Q}

\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}

\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\OO}{\mathbb Z[i]}
\newcommand{\F}{\mathcal F}
\newcommand{\PP}{\mathcal P}
\newcommand{\UU}{\mathcal U}

\newcommand{\NN}{\mathfrak N}

\newcommand{\pr}{\mathbb P}

\newcommand{\ra}{\mathfrak a}
\newcommand{\rb}{\mathfrak b}
\newcommand{\rd}{\mathfrak d}
\newcommand{\rp}{\mathfrak p}
\newcommand{\rr}{\mathfrak r}
\newcommand{\rv}{\mathfrak v}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\atan}{arctan}
\begin{document}
\begin{center}
{\LARGE\bfseries Liouville correlations in blocks\\[3pt]
of Farey fractions\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Give the reduced fraction $a/q$ the sign $\lambda(q^2+a^2)$,
where $\lambda$ is the Liouville function.
For two fractions a fixed positive number of steps apart in
the Farey sequence of order $N$, we show that each of the four
pairs of signs has limiting frequency $1/4$. The number of
steps can grow as $(\log N)^{o(1)}$.
The conclusion survives bounded Lipschitz tests on the whole
intervening block, with arbitrary dependence on residues of its
numerators and denominators modulo a small integer.

For neighbours the product of signs is $\lambda(n^2+1)$ with
$n=qq'+aa'$. The same $n$ can occur several times. Our result
keeps these multiplicities and leaves the usual average over
integers open. For a single sign we can even group the pairs
by $n$ and sum the absolute imbalances, with a saving of a power
of $\log N$. We prove cancellation at each small nonzero
determinant by transferring Gaussian prime factors between
the columns. For signed angular sums on primitive Gaussian ideals we
also show that the mean modulus is smaller in order than
the root mean square, even in frequency intervals shorter
than the norm range.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.22em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\input{signs}
\input{directions}
\input{inventory}
\input{transfer}
\input{phases}
\input{frequencies}
\input{extraction}
\input{pairs}
\input{step}
\input{applications}
\input{observations}
\input{moments}
\input{martingale}
\input{references}

\end{document}

%% file: signs.tex
\section{Two signs in a Farey sequence}\label{sec:signs}

List the reduced fractions in $[0,1]$ of denominator at most $N$
in increasing order, including $0/1$ and $1/1$. Write
\[
  \F_N=(a_i/q_i)_{1\le i\le M},\qquad
  v_i=(q_i,a_i),\qquad Q(x,y)=x^2+y^2.
\]
We use the same notation $Q(x+iy)=x^2+y^2$ for the
Gaussian norm. The Liouville function is $\lambda(n)=(-1)^{\Omega(n)}$,
where $\Omega$ counts the prime factors with multiplicity.
Give the $i$th fraction the sign $\epsilon_i=\lambda(Q(v_i))$.
Our question is how often two signs agree when we prescribe
the number of steps between their fractions.

For neighbours there is an exact connection to a fixed
irreducible polynomial. Since $\det(v_i,v_{i+1})=1$,
\begin{equation}\label{eq:opening}
 \epsilon_i\epsilon_{i+1}=\lambda(n_i^2+1),\qquad
 n_i=q_iq_{i+1}+a_ia_{i+1}.
\end{equation}
For instance, in $\F_5$ the pairs $(1/5,1/4)$ and $(3/5,2/3)$
both give $n_i=21$. They give the two factorizations
$26\cdot17=34\cdot13=21^2+1$.
We count both occurrences. The multiplicity matters because
a pair of long vectors supplies a divisor of $n_i^2+1$ near
$n_i$. The unrestricted mean of $\lambda(n^2+1)$ remains open.

Throughout the paper let
\[
             L=\log X,\qquad \ell=\log L,\qquad
             R\ge\ell,\qquad \log R=o(\ell).
\]
For fractions of order $N$ we take $X=N^2$. The parameters
below may vary with $N$. An implied constant is independent
of these choices for all sufficiently large $N$ along each
such sequence. All logarithms are natural.

\begin{thm}\label{th:farey}
For $1\le j\le R$ and $s,t\in\{-1,1\}$ we have
\begin{equation}\label{eq:four}
 \frac1{M-j}\#\{i\le M-j:\epsilon_i=s,\ \epsilon_{i+j}=t\}
      =\frac14+O\left(\left(\frac{\log R}{\ell}\right)^2\right).
\end{equation}
\end{thm}

In particular the number of neighbours of opposite colours is
$(1/2+o(1))M$. Here
$M=1+\sum_{q\le N}\varphi(q)\sim 3N^2/\pi^2$.
The shift $j$ in the theorem can be any $(\log N)^{o(1)}$.
At $j=1$, taking $R=\ell$ gives
\[
       \sum_{i<M}\lambda(n_i^2+1)\ll
          N^2\left(\frac{\log\log\log N}{\log\log N}\right)^2 .
\]

\subsect{Observations on the intermediate fractions}
Choose $1\le m\le R$. For each possible list of $j+1$ vectors
modulo $m$ take a complex function on $[0,1]^{2(j+1)}$ bounded
by one in modulus, with Lipschitz constant at most $R$ in the
maximum norm. Use this same collection throughout $\F_N$.
At position $i$ use the residues of $v_i,\ldots,v_{i+j}$ to
choose the function, and evaluate it at
$(v_i/N,\ldots,v_{i+j}/N)$. Call the result $B_i$.
For example one may restrict an intermediate denominator
to a specified set of residues and weight a pair by the smaller
of the endpoint denominators divided by $N$.

Put $n_{i,j}=v_i\cdot v_{i+j}$ and $h_{i,j}=\det(v_i,v_{i+j})$.

\begin{thm}\label{th:observations}
Uniformly over these observations and $1\le j,m\le R$,
for $f_1,f_2$ each equal to $\lambda$ or the M\"obius function
$\mu$, we have
\begin{align}
  \abs{\sum_{i\le M-j} B_i f_1(Q(v_i)) f_2(Q(v_{i+j}))}
          &\ll X\left(\frac{\log R}{\ell}\right)^2,     \label{eq:double}\\
  \max_{r\in\{0,j\}}\sum_{n,h}
       \abs{\sum_{\substack{i\le M-j\\ (n_{i,j},h_{i,j})=(n,h)}}
                                     B_i f_1(Q(v_{i+r}))}
          &\ll_A X R^{-A}\qquad(A>0).                 \label{eq:single}
\end{align}
There is also a constant $\kappa>0$ such that the left
side of \eqref{eq:single} is at most $X L^{-\kappa}$ when
$j$, $m$ and the Lipschitz bound are all at most $L^\kappa$.
In particular the total weight of the pairs of signs $(s,t)$
is $\tfrac14\sum_{i\le M-j}B_i$ up to the error in
\eqref{eq:double}.
\end{thm}

The last assertion follows by expanding
$(1+s\epsilon_i)(1+t\epsilon_{i+j})/4$. The error is measured
against the length of the full sequence. The theorem does
not assert relative equidistribution for every rare observation,
or a law for three signs at once.

For neighbours and $B_i=1$, let $m_\pm(n)$ count pairs
with $n_i=n$ and \emph{first} sign $\pm1$. We obtain
\[
           \sum_n |m_+(n)-m_-(n)|\le X L^{-\kappa}.
\]
This measures imbalance even if the preferred sign varies
from one integer to the next. The analogous absolute sum for
the product of signs equals $M-1$ by \eqref{eq:opening}.

\subsect{Rank and determinant}
Write $w=v_i$ and $z=v_{i+j}$, and identify $(q,a)$ with
$q+ia$ in $\OO$. In complex notation we write $i$ for
$\sqrt{-1}$ as well as using $i$ for the position in $\F_N$.
Then
\begin{equation}\label{eq:basic}
       z\bar w=n+ih,\qquad
       n=w\cdot z,\qquad h=\det(w,z),\qquad
       Q(z)Q(w)=n^2+h^2 .
\end{equation}
The determinant $h$ need not be $j$. For example, the
fractions $1/3$ and $2/3$ in $\F_5$ have distance four and
determinant three. For every $j$ the sum of the determinants
over positions is at most $jN^2$, by summing the differences
of the fractions. Thus it suffices to study small positive
determinants individually. At fixed $h$ the real positions
and a single residue of the endpoints specify the intermediate
fractions. We will use this description even for $j$ growing.

Classical work on the spacing and correlations of Farey
fractions includes \cite{ABCZ,BCZ,BZ}. For the dynamics
of consecutive denominators see Athreya and Cheung \cite{AC}.
For arithmetic restrictions on the denominators see, for
example, \cite{Odd,Lu}. Korolev \cite{KorI,KorII} colours
fractions according to a residue of the denominator and
counts the intermediate fractions between successive
occurrences of a colour. Such a restriction on a block can
be included in $B_i$.

The average of a single sign without further conditions
already follows from work on multiplicative functions on
sums of two squares. See Donoso, Le, Moreira and Sun
\cite[Theorem A]{DLMS} and, for coprime pairs, Wang
\cite[Corollary 1.3]{Wang}. Indeed for $f=\lambda$ the
product in the latter formula vanishes by Mertens' theorem,
and symmetry reduces the square to the Farey triangle.
Our single-sign bound keeps the rank condition and groups
the summands by their scalar product and determinant.

In \cite{Farey} a lower
bound for pairs of opposite signs was used to obtain distinct
arguments of a monic quadratic with each sign.
Here we keep the determinant and seek cancellation, so
we need to compare two counts to within a small error.
In \cite{Roots} a selection of arguments by the prime
factors of a divisor allowed both signs to be counted
with each argument taken once. We study all the Farey
pairs here and retain the number of representations.

\subsect{The two uses of a factorization}
If $p$ divides $n^2+h^2$ once and $p\nmid h$, then a prescribed
Gaussian prime above $p$ divides either $z$ or $\bar w$.
Moving it from one side to the other reverses a single
Liouville sign and preserves the product. For one sign we
can average over the moves and finish. For two signs we use
these same moves to change the relative sizes of the two
columns. The purpose is to sum over a longer interval of
points on the line $\det(w,z)=h$ for each fixed short column.

Squaring the sum on a line introduces another pair of long
columns with a prescribed relation modulo the step between
them. This is the second use of the factorization. It replaces
most of the congruence by its average. The remaining estimate
is an angular second moment with selected prime divisors.
We use ingredients of the short interval method of
Matom\"aki and Radziwi\l\l~\cite{MR}, its sector version
in J\"arviniemi and Ter\"av\"ainen \cite{JT}, and the estimates
over roots of quadratic congruences in \cite{Roots}.
The comparison among the possible choices of a prime range
is related to Menon's treatment of the sieve error \cite{Menon}.
Here we can choose \emph{which column} to lengthen.
To discard a pair, both columns have to fail. As a result,
the cost of missing the first range enters squared.

%% file: directions.tex
\section{Angular sums below the length of the norm interval}\label{sec:directions}

The determinant estimate has a second application.
Let $\ra$ denote an integral nonzero ideal in $\OO$ and
write $\NN\ra$ for its norm. It is primitive if it is not
divisible by $(a)$ for any rational integer $a>1$.
Equivalently, a generator has coprime coordinates.
Write $\xi_k((z))=\exp(4ik\arg z)$, $k\in\Z$. For
$f=\lambda$ or $\mu$ consider
\begin{equation}\label{eq:D}
       D_k(X)=\frac{1}{\sqrt X}
            \sum_{\ra\ {\rm primitive}} f(\NN\ra)\xi_k(\ra)
                                               V(\NN\ra/X),
\end{equation}
where $V$ is fixed, either smooth with compact support in $(0,\infty)$ or
a constant times the indicator of a fixed compact interval
in $(0,\infty)$. Normalize by $\int_0^\infty |V|^2=1$.
Define
\begin{equation}\label{eq:cf}
  c_\lambda=\frac{\pi}{4\zeta(2)},\qquad
  c_\mu=c_\lambda\prod_{p\equiv1\bmod4}
                  \frac{1+2/p}{1+2/(p-1)} .
\end{equation}

\begin{thm}\label{th:low}
Let $J$ be the integers in an interval of length $X/H$
and centre of absolute value at most $X\ell^C$, for fixed
$C>0$. If
\begin{equation}\label{eq:length}
           1\le H=o\big((\ell/\log\ell)^2\big),
\end{equation}
then
\begin{equation}\label{eq:moments}
 \frac1{|J|}\sum_{k\in J}|D_k(X)|^{2q}
       \longrightarrow
       \begin{cases}
           0&\text{if }0<q<1,\\
           c_f&\text{if }q=1 .
       \end{cases}
\end{equation}
\end{thm}

For instance, on a dyadic interval of norms, the unnormalized
sum has mean modulus $o(\sqrt X)$ although its root mean
square has order $\sqrt X$. Two distinct primitive directions
can be at distance comparable to $1/X$. For $H$ large
the average in \eqref{eq:moments} does not resolve them by
spacing alone.

We record the effect of imposing a condition on three
prime factors. All prime ranges below consist of rational
primes $p\equiv1\bmod4$. Define $G_*(n)=1$ if at least
one prime in each of the following ranges divides $n$,
and put $G_*(n)=0$ otherwise. We use the ranges
\begin{equation}\label{eq:ranges}
\begin{aligned}
 \PP_1:\ &\sqrt{\ell\log R}<\log p\le\ell/40,\\
 \PP_2:\ &\ell^2<\log p\le\ell^6,\\
 \PP_3:\ &L/\ell^{16}<\log p\le L/\ell^{12}.
\end{aligned}
\end{equation}
Write $D_k^*(X)$ for \eqref{eq:D} with the extra factor
$G_*(\NN\ra)$.

\begin{thm}\label{th:three}
For every fixed $C>0$, \eqref{eq:moments} holds for
$D_k^*(X)$ with $1\le H\le R^C$ and the centre bounded
by $X R^C$ in absolute value. The condition $G_*=1$
retains a proportion tending to one of the primitive
ideals of norm in $(X,2X]$. It also satisfies
\[
             \#\{N<n\le2N:G_*(n^2+1)=0\}=o(N)
                       \qquad(X=N^2).
\]
\end{thm}

For the density assertions, count the primes from each
range dividing the norm. The sums of $2/p$ on the three
ranges tend to infinity by Mertens' theorem in progressions
modulo four. For all ideals, before restriction to primitive
ones, the proportion divisible by a particular prime ideal
of norm $p$ is $1/p+O(X^{-1/2})$ by counting lattice points.
The two orientations overlap with density $1/p^2$ up to the
same error. On the line $n+i$ there are two roots modulo
$p$. In both cases the corresponding two-prime densities
multiply up to an error $O(X^{-1/2})$. All the primes are
$X^{o(1)}$, so the variances are bounded by the means plus
$O(1)$. Chebyshev's inequality gives the assertions, since
primitive ideals have positive density.

Harper \cite{Harper} established bounds below the square
root scale for typical character and zeta sums by conditioning
on short prime sums. For Hecke eigenvalues see
Hamdan, Leung and Wong \cite{HLW} and Xu and Zheng
\cite{XZ}. We use a qualitative version of the conditioning
argument. The two orientations above a split prime
contribute inverse phases. For any fixed finite set of primes
we compute the limiting second moment with an arbitrary
continuous weight in these phases. The terms of unequal
directions in that computation are precisely where the
arithmetic of \eqref{eq:basic} enters.

\subsect{Distance from an estimate on a single line}
Angular inversion for $n+i$ in a box of size $N$ uses frequencies
of order $N$ and a radial phase depending on $k/N$,
as in \cite[Section 2]{Line}. For example the angular distance
between $n+i$ and $n+2i$ is of order $1/N$.
To apply the low moment conclusion directly one would need
to take $H$ of order $\sqrt X$. We reach every
$H=(\log X)^{o(1)}$ after imposing \eqref{eq:ranges}.
The number of determinants to control in the second moment
is of order $H$.

\subsect{Plan of proof}
Sections~\ref{sec:inventory}--\ref{sec:phases} compare
the different choices of a divisor. Sections~\ref{sec:frequencies}--%
\ref{sec:step} handle the long column and the condition on its
step. We assemble the estimates in Section~\ref{sec:applications}.
The proof then divides into the Farey applications in
Section~\ref{sec:observations} and the angular moments in
Sections~\ref{sec:moments} and \ref{sec:martingale}.

%% file: inventory.tex
\section{Counting choices of Gaussian prime factors}\label{sec:inventory}

We will use several scales $Z$ between $X L^{-C}$ and $X L^C$,
with $C$ fixed. The same $L$ and $\ell$ can be used throughout.
A bound $R^{O(1)}$ on smooth functions and their derivatives
will allow a different fixed exponent at each fixed order.
The variable $R$ will be useful when the cost of summing over
many congruence classes has to be compared with the density
of a set of integers.

\subsect{A local count}
Here is the estimate for matrices that we need. For columns
$(a,c)$ and $(u,b)$ impose
\[
  ab-cu=h,\qquad (a,c)=1,\qquad
  a\in I_a,\quad c\in I_c,\quad u\in I_u
\]
where $1\le |h|\le Z^{1/10}$, $a>0$, $a=Z^{1/2+o(1)}$
and $|c|,|u|\le Z^{1/2+o(1)}$.
In one class of the four entries modulo $q=Z^{o(1)}$
of determinant $h$ with $(a,c,q)=1$, the count is
\begin{equation}\label{eq:box}
   \frac{|I_c|\,|I_u|\int_{I_a} dx/x}{\zeta(2)J(q)}
                   +O(\sqrt{|h|}\,Z^{3/4+o(1)}),\qquad
   J(q)=q^3\prod_{p\mid q}(1-p^{-2}).
\end{equation}
There are $J(q)$ such classes. For a fixed ratio of the
sizes this is \cite[Lemma 4.1]{Roots}, see also
\cite[Lemma 2.1]{Quad}. We recall why the losses above
are permissible.

Fix a representative $(a_*,c_*,u_*,b_*)$ of the class. At
$a\equiv a_*\bmod q$ write $u=u_*+qi$, $c=c_*+qj$.
The equation for $b$ with its residue becomes
\[
 qij+c_*i+u_*j+(c_*u_*-ab_*+h)/q=0\bmod a.
\]
Write $a=a_0a_1$ with $(a_0,q)=1$ and $a_1$ supported
on primes of $q$. Modulo $a_1$, $c$ is a unit and $j$
determines $i$. Modulo $a_0$ we have $cu=-h$ on units $c$.
Hence at nonzero frequencies $(s,t)$ in $i,j$ the complete
sum is bounded by
\[
   a_1\tau(a_0)\sqrt{|h|a_0(s,t,a_0)}
\]
by the Weil bound for Kloosterman sums, for instance
\cite[Lemma 10.4]{Maynard}. Here $\tau$ counts divisors.
The normalized interval coefficients at a nonzero centred
frequency $s$ are $O(1/|s|)$, and at zero $Z^{o(1)}$.
Using $\sqrt{(s,t,a_0)}\le\sum_{d\mid(s,t,a_0)}\sqrt d$
costs $Z^{o(1)}$ since at least one harmonic sum is over
nonzero multiples of $d$. Also
\[
        \sum_{a\le U}\sqrt{a_1}
          \le U\prod_{p\mid q}(1-p^{-1/2})^{-1}=U Z^{o(1)}.
\]
This gives the stated error. The zero frequencies use
$a_1\varphi(a_0)$ complete solutions and give
\[
 \frac{|I_c|\,|I_u|}{q^2a}
              \sum_{\substack{d\mid a\\(d,q)=1}}\frac{\mu(d)}d
                           +O(Z^{o(1)}).
\]
Summing $1/a$ in the class of $a_*$ over $d\mid a$ gives
$(qd)^{-1}\int_{I_a}dx/x+O(Z^{-1/2+o(1)})$.
Extending the main series proves \eqref{eq:box}.

\subsect{The factorizations to be compared}
Fix $d\in\OO\setminus\{0\}$ and write $D=Q(d)$. Consider
\begin{equation}\label{eq:incidence}
  dz\bar w=n+ih,\qquad n\asymp Z,\qquad
        z,w\text{ primitive},\qquad 1\le |h|\le Z^{1/10},
\end{equation}
where $n>0$ and all associates satisfying the equation
are counted. We restrict $x=\log(Q(z)/Z)$ to an interval
of bounded length with centre of absolute value $L^{o(1)}$
or less. We will compare two such intervals, whose centres
may depend on $X$. Choose a positive integer $m\le L^C$
and use the primes
\begin{equation}\label{eq:movable}
   p\equiv1\bmod4,\qquad A_0=\ell^8<\log p\le T=L/\ell^{20},
           \qquad p\nmid hDm .
\end{equation}
Let $S$ consist of those primes in \eqref{eq:movable} that
divide $n^2+h^2$ exactly once. For each of them choose a fixed
generator $\pi$ for the prime ideal above $p$ which divides
$(n+ih)$. Use the same convention for every occurrence of
that ideal. In a factorization record the subset $J\subseteq S$
of these primes on the side $z$. Then
\begin{equation}\label{eq:orbit}
            z=z_0\prod_{p\in J}\pi,\qquad
            w=w_0\prod_{p\in S\setminus J}\bar\pi.
\end{equation}
At fixed $n,z_0,w_0$ all $2^{|S|}$ choices are possible,
including those that leave the prescribed interval.
Indeed the total valuation is one and both vectors remain
primitive. The choice of prime ideal above each $p$ will
be called its orientation.

\begin{lem}\label{lem:inventory}
For upper bounds on \eqref{eq:incidence}, use the following
law on lists. Include primes in \eqref{eq:movable} independently
with probabilities $g(p)=4/p+O(1/p^2)$ given below. Conditionally
on inclusion, choose the orientation and the side by independent
fair choices. If $\mathcal E$ specifies the resulting list and
the two choices, a majorant for the count with $x$ in a
subinterval of length $l$ is
\[
                         O(Zl)\pr(\mathcal E)
\]
up to errors summing to $O_B(ZL^{-B})$ for each fixed $B$.
For each list one may use disjoint subdivisions into $Z^{o(1)}$
intervals and multiply the bounds by nonnegative costs bounded
by a fixed power of $L$. Lists of size $>\ell^2$ may be
omitted at the same error.
\end{lem}

\begin{proof}
Use columns $w,dz$ of determinant $h$. For an upper bound
drop the condition $d\mid dz$ and primitivity on that side.
Rotate both columns by a unit to make the pivot comparable
to $|w|$. If $P$ is the scale of $|dz|^2$, put
\[
  w=(a,c),\qquad dz=(u,(h+cu)/a),\qquad
  v=\sqrt P\,w/Z,\qquad r=uZ/(aP).
\]
Here $P=Z^{1+o(1)}$. On this chart $|v|$, $v_1$ and $r$
are bounded above and away from zero. We have
\[
 \frac nZ=r|v|^2+O(|h|/Z),\qquad
 \frac{|dz|^2}P=r^2|v|^2+O(|h|/Z),\qquad
             \frac{da\,dc\,du}{a}=Z\,dv\,dr .
\]
Thus the volume for a subinterval is $O(Z(l+|h|/Z))$.
Covering it by boxes of mesh $Z^{-1/100}$ in $v,u/\sqrt P$
adds $O(Z^{99/100})$ to the volume. There are $O(Z^{3/100})$
boxes, so \eqref{eq:box} has room for all $Z^{o(1)}$ choices
below.

The term of volume in \eqref{eq:box} is uniform in the allowed
classes. Modulo $p^2$ let $g(p)$ be the probability that
the product of the two norms has valuation exactly one.
Each column is uniform among the primitive classes since
$p\nmid h$. Modulo $p$ each column lies on one of the two
isotropic lines with probability $2/(p+1)$. Simultaneous hits
cost $O(p^{-2})$ since the columns cannot be proportional.
Lifting a hit to a norm divisible by $p^2$ also costs
$O(p^{-2})$ in total. This proves the formula for $g(p)$.
Exchanging the columns and negating one gives equality for
the two choices of side. Conjugation of both columns followed
by negation of one preserves the side and interchanges the
orientations. In both operations the complex product
of the second column with the conjugate of the first changes
to the negative of its conjugate. These symmetries apply
to the local classes used in the volume term.
The Chinese remainder theorem multiplies the
local probabilities.

For a prescribed list of size at most $\ell^2$ and choices,
impose the indicated events. Bound the absence of all the
other events by Bonferroni at the next even order above
$\ell^2$. The total error in the probability of the lists
is bounded by
\[
      \exp(O(\ell))
       (C_1\ell)^{\lfloor\ell^2\rfloor}/\lfloor\ell^2\rfloor!
\]
by summing over choices, since $\sum g(p)=O(\ell)$.
In this error sum the lengths of disjoint subintervals first.
The factorial moment of the same order also bounds the
exceptional large lists. Every modulus is at most
$\exp(O(\ell^2 T))=Z^{o(1)}$. The numbers of terms,
classes and subdivisions are $Z^{o(1)}$, so the geometric
and counting errors are admissible.
\end{proof}

%% file: transfer.tex
\section{Moving the norm interval}\label{sec:transfer}

The factor multiplying our summand when a prime moves from
$\bar w$ to $z$ will distinguish three situations. Let
$\Psi$ be a character on ideals prime to $m$ given by
\begin{equation}\label{eq:psi}
       \Psi((\alpha))=e^{il\arg\alpha}\chi(\alpha\bmod m),
   \qquad |l|\le L^C,\quad
          \chi\text{ a character of }(\OO/m\OO)^\times .
\end{equation}
Here $l$ is integral and the product is one on units of $\OO$.
The principal character has value one on all these ideals.
Let $a(z,w)$ have modulus at most one on \eqref{eq:incidence},
including the full groups in \eqref{eq:orbit}, and suppose
\begin{equation}\label{eq:move}
             a(\pi z,w/\bar\pi)=\sigma\Psi((\pi))a(z,w)
                    \quad(\sigma=1\text{ or }-1)
\end{equation}
whenever the left side adds a prime to $J$.
Zeros of the weight are allowed. An extra factor of modulus at most one depending on $n$
alone can be arbitrary.

\begin{prop}\label{prop:move}
Put $\delta_0=3/2-\sqrt2$. For a smooth function $U$
supported in an interval as in Section~\ref{sec:inventory}
with derivatives of every fixed order, including zero,
bounded by $L^{o(1)}$, put
\[
  \mathcal S(U)=\sum_{n\asymp Z}
       \left|\sum_{\substack{z,w\ \mathrm{as\ in}\ \eqref{eq:incidence}\\
                                n\ \mathrm{fixed}}}
                   a(z,w) U(\log(Q(z)/Z))\right|.
\]
If $\sigma=1$ and $\Psi$ is nonprincipal, or if $\sigma=-1$
and $m=L^{o(1)}$, then
\begin{equation}\label{eq:movecancel}
              \mathcal S(U)\ll Z L^{-\delta_0+o(1)}.
\end{equation}
For $\sigma=1$ and $\Psi$ principal, we have
\begin{equation}\label{eq:movedifference}
       \mathcal S(U-U(\cdot-u))\ll Z L^{-\delta_0+o(1)}
                                   \qquad (|u|\le L^{o(1)}).
\end{equation}
\end{prop}

For a single sign $\lambda(Q(z))$ the multiplier is $-1$.
For the product of signs it is $+1$, so
\eqref{eq:movedifference} allows us to move an interval
before estimating that product. Both properties survive
a squarefree restriction on either column, since the movable
primes have total valuation one.

\begin{proof}
Denote the input function by $F$, equal to $U$ or the
difference in \eqref{eq:movedifference}. Put $j=|S|$ and
define a complex measure
\[
    \nu=2^{-j}\sum_{J\subseteq S}
       \Big(\prod_{p\in J}\sigma\Psi((\pi))\Big)
                     \delta_{-\sum_{p\in J}\log p}.
\]
It depends on the orientations, but not on the observed
choice of side. For the entire group at fixed $n,z_0,w_0$,
the cost is at most $2^j|(F*\nu)(x_0)|$, where
$x_0=\log(Q(z_0)/Z)$. We claim that
\begin{equation}\label{eq:probability}
             \mathcal S(F)\ll Z\,\E\norm{F*\nu}_1+O(ZL^{-5})
\end{equation}
with the law of Lemma~\ref{lem:inventory}.

To see this, give each observed assignment its absolute
weight $|F(x)|$ multiplied by
\[
     \frac{|(F*\nu)(x_0)|}{(|F|*|\nu|)(x_0)},\qquad
                  x_0=x-\sum_{p\in J}\log p.
\]
Distinct subsets give distinct products by unique
factorization, so $|\nu|$ assigns mass $2^{-j}$ to each
point. Use zero if the denominator vanishes. These weights sum
exactly to the cost just given. The quotient is at most one.
First approximate $F$ uniformly by a step function to
precision $L^{-10}$ on the two intervals using $L^{O(1)}$
steps. The quotient is then constant on $Z^{o(1)}$ pieces
at each assignment with $j\le\ell^2$. Apply the lemma,
integrate in $x_0$ and sum on $J$. Its conditional probability
$2^{-j}$ gives back the denominator, which proves
\eqref{eq:probability} for the step function. The errors in
making and reversing the approximation follow from the
$O(Z)$ count on the intervals and $\norm{\nu}_{\rm TV}=1$.

\subsect{A weighted application of Plancherel}
Use $\widehat F(t)=\int F(x)e^{-itx}\dd x$.
For fixed $1<b<2$,
\begin{align}
  \E b^{-j}&=L^{-2+2/b+o(1)},                                  \label{eq:first}\\
  \log\E\left[b^j|\widehat\nu(-t)|^2\right]
    &\le(b-2)\ell+
      b\sigma\,\Re\sum_{\pi}\frac{\Psi((\pi))}{p^{1+it}}
                                                    +o(\ell).  \label{eq:second}
\end{align}
The sum runs over both prime ideals for each base in
\eqref{eq:movable}. Indeed $\sum g(p)=2\log(T/A_0)+o(1)$
by Mertens' theorem, since the excluded divisors of $hDm$
cost $O(L e^{-A_0})$. The transform contributes the
factor $(1+\sigma\Psi((\pi))p^{-it})/2$ at each included
prime. Upon squaring and averaging over the two orientations,
each has coefficient $bg(p)/4=b/p+O(p^{-2})$ in the
real part. This gives \eqref{eq:second}.

Write $\mathcal L(s,\Psi)$ for the Hecke $L$-function with
primes over $m$ omitted. At $s_0=1+1/T+it$,
\[
      \Re\sum_{\pi}\frac{\Psi((\pi))}{p^{1+it}}
                =\log|\mathcal L(s_0,\Psi)|+O(\log\ell).
\]
In fact the prime powers and the degree two primes cost
$O(1)$ and the primes of logarithm at most $A_0$ cost
$O(\log A_0)$. Below $e^T$ use $1-p^{-1/T}\le(\log p)/T$,
and above it use Chebyshev's bound on successive intervals
of length $T$ in the logarithm.

By Lemma~\ref{lem:smallL} below, on $|t|\le L^2$ the right
side of \eqref{eq:second} is at most $(b-2)\ell+o(\ell)$
in the cases of \eqref{eq:movecancel}. In the remaining
case an extra $b\log^+(1/|t|)$ suffices. There
$|\widehat F(t)|\le\min(2,|ut|)|\widehat U(t)|$, so its
square absorbs the singularity. For $|t|>L^2$ use rapid
decay with $\E b^j=L^{O(1)}$. Plancherel now gives
\[
               \E[b^j\norm{F*\nu}_2^2]\ll L^{b-2+o(1)}.
\]
When $j\le\ell^2$ the support has length $O(1+\ell^2T)$.
Cauchy's inequality in the real variable and then in the
lists, with the reciprocal weight from \eqref{eq:first},
gives
\[
 \E\norm{F*\nu}_1
   \le L^{1/2+o(1)}(\E b^{-j})^{1/2}
                   (\E[b^j\norm{F*\nu}_2^2])^{1/2}+O(L^{-5})
   \ll L^{(b+2/b-3)/2+o(1)}.
\]
Here the discarded lists use the factorial tail in
Lemma~\ref{lem:inventory}. Choose $b=\sqrt2$ and apply
\eqref{eq:probability}.
\end{proof}

%% file: phases.tex
\section{Small characters and residue conditions}\label{sec:phases}

\begin{lem}\label{lem:smallL}
In the notation of \eqref{eq:psi}, for $m\le L^C$ and
$|t|\le L^2$ we have
\[
  |\mathcal L(s_0,\Psi)|\ll_C
       1+\ell+\ind_{\Psi\ {\rm principal}}|s_0-1|^{-1}.
\]
For $m=L^{o(1)}$ we also have
$|\mathcal L(s_0,\Psi)|^{-1}\le L^{o(1)}$.
\end{lem}

\begin{proof}
For a nonprincipal character,
\[
           \sum_{\NN\ra\le x}\Psi(\ra)
                    \ll (1+|l|)m^2\sqrt x
\]
where the character is zero at ideals not prime to $m$.
Count the generators in a disk in classes modulo $m$,
dividing by four. In each class comparison with the
integral divided by the area of a cell costs
$O((1+|l|)\sqrt x)$, from the boundary and the gradient
$O(|l|/|z|)$ outside a central cell. The integral is zero
for $l\ne0$, and for $l=0$ the sum of the character over
classes is zero. Partial summation above a sufficiently
large power of $L$ thus costs $O(1)$ even for the first
derivative on $1\le\Re s\le2$, $|\Im s|\le 2L^2$.
Below it use absolute values. This proves the upper bound
and gives $O_C((1+\ell)^2)$ for the derivative. For the
principal character the same argument includes the integral
of a constant density bounded by $\pi/4$. The tail starting
at $U$ contributes a multiple of $U^{1-s}/(s-1)$, giving
the asserted bound.

For the lower bound first take a nonprincipal character.
Fix $0<\epsilon<1/2$, $\Delta=L^{-\epsilon}$. If $\Psi^2$
is nonprincipal or $|t|\ge\sqrt\Delta$, positivity of
$3+4\cos x+\cos(2x)$ at prime ideal powers gives
\[
 |\mathcal L(1+\Delta+it,\Psi)|
      \gg \Delta^{3/4}|\mathcal L(1+\Delta+2it,\Psi^2)|^{-1/4}
      \gg L^{-7\epsilon/8-o(1)}.
\]
The cost of moving to $s_0$ is $O(\Delta(1+\ell)^2)$.
In the remaining case $\Psi$ is quadratic of type zero.
For the primitive character the class number formula gives
$\mathcal L(1,\Psi_{\rm prim})\gg 1/m$, as in
\cite[Appendix, final paragraph]{Roots}. Indeed the
quadratic extension of $\Q(i)$ has absolute discriminant
$O(m^2)$ by the conductor-discriminant formula. Its
regulator is bounded below in this fixed degree and we
take the quotient of the two zeta residues. The omitted
Euler factors and their inverses cost $L^{o(1)}$ in product.
The derivative bound suffices again. For the principal
character use the pole of $\zeta_{\Q(i)}$ in a fixed small
neighbourhood of one and the same positivity argument
with the derivative away from the pole elsewhere.
Let $\epsilon$ decrease to zero.
\end{proof}

\subsect{Separating a real direction from a finite residue}
In \eqref{eq:incidence} a transfer $\pi$ acts on
$z,w\bmod m$ by the rule
\begin{equation}\label{eq:action}
          u\cdot(z,w)=(uz,\bar u^{-1}w),
                         \qquad u\in\UU=(\OO/m\OO)^\times
\end{equation}
with $u$ the image of $\pi$. The residue of either vector
may be a nonunit. At frequency $l$ in $\arg z$ project
a function $B$ of the two residues onto the components
\[
         B_\chi(z,w)=\frac1{|\UU|}\sum_{u\in\UU}\overline{\chi(u)}
                                          B(u\cdot(z,w)).
\]
Then $B_\chi$ transforms by $\chi$ under \eqref{eq:action}
and $B=\sum_\chi B_\chi$. Averaging a test over the four
simultaneous rotations leaves only components for which
$e^{il\arg\varepsilon}\chi(\varepsilon)=1$ at every unit
$\varepsilon$ of $\OO$. This gives exactly \eqref{eq:psi}.
The only principal component has $l=0$ and $\chi$ trivial.
For example, the arguments of the elements congruent to
one modulo $m$ are dense, forcing $l=0$ in a principal
component.

In using Proposition~\ref{prop:move} we also allow a smooth
weight depending on $n/Z$ with support in a fixed compact
subinterval of $(0,\infty)$. Expand in a Fourier series
on a larger interval after extension by zero. Two integrations
by parts give bounds for every required derivative in
the other variables with a summable factor $(1+|r|)^{-2}$
at Fourier index $r$. The exponential in $n$ is constant
on each group. This proves the same bound after summation.
For the difference in \eqref{eq:movedifference} the shift
is the same for every term.

%% file: frequencies.tex
\section{Estimates for the longer column}\label{sec:frequencies}

From now on use the scales
\begin{equation}\label{eq:scales}
   X R^{-C}\le Z\le X R^C,\qquad
    K=L^{1/20},\qquad Y=ZK,\qquad Y_0=Z/K .
\end{equation}
The two inequalities $1/40<1/20<\delta_0$ serve different
purposes. A prime from the first range in \eqref{eq:ranges}
leaves an interval longer than $Z$ after division out of
$Y$. Later we can afford to pay the cost $K$ when estimating
the nonprincipal terms of a congruence by
Proposition~\ref{prop:move}.

Use $G=G_*$ or $G=G_B$ where $G_B$ has the definition
in \eqref{eq:ranges} with lower endpoint $B\log R$ in the
first range in place of $\sqrt{\ell\log R}$. Put
\[
           W(n)=f(n)G(n),\qquad f=\lambda\ \text{or}\ \mu .
\]
In each estimate with $G_B$, take the constant $B$ sufficiently
large in terms of the other fixed parameters, including the
requested power saving. The case $G_*$ allows arbitrary
fixed powers without changing the weight.

\begin{prop}\label{prop:angle}
Let $m\le R^C$, $a\in\OO/m\OO$ and let $I$ be any interval
in $[cY,c'Y]$ for fixed $0<c<c'$. With $z$ running over
all primitive Gaussian integers, we have
\begin{equation}\label{eq:angle}
  \sum_{|k|\le ZR^C}\abs{\sum_{\substack{Q(z)\in I\\z\equiv a\bmod m}}
            W(Q(z))e^{ik\arg z}}^2\ll_{A,C,c,c'} Y^2 R^{-A}
                       \qquad(A>0).
\end{equation}
\end{prop}

We give the analytic inputs and prove the proposition
in Section~\ref{sec:extraction}. For primitive ideals of norm
up to $2V$, $V\ge1$, the ordinary large sieve gives
\begin{equation}\label{eq:ordinary}
   \sum_{k\in J}\abs{\sum_\ra a_\ra \xi_k(\ra)}^2
               \ll(V+|J|)\sum_\ra|a_\ra|^2
\end{equation}
for any interval of integers $J$. Indeed the directions
modulo $\pi/2$ have spacing $\gg1/V$ by the nonzero integral
determinant of distinct primitive directions. By duality it
suffices to sample a trigonometric polynomial of degree
$O(|J|)$ on these points. Compare with its squared modulus
integrated on disjoint intervals of length $\asymp1/V$,
using Cauchy's inequality on the derivative of the squared
modulus. For generators with frequencies $e^{ik\arg z}$,
split $k$ modulo four and group associates. The coefficients
may be arbitrary, and bounded multiplicity costs a constant.

\begin{lem}[{\cite[Lemma 10.3]{Roots}}]\label{lem:sparse}
There is $\eta>0$ such that if $V^{9/10}\le V'\le V$
and $J\subseteq[-V,V]\cap\Z$ has size at most $V^\eta$,
then for any coefficients on ideals of norm in $(V',2V']$,
\[
   \sum_{k\in J}\abs{\sum_\ra a_\ra\xi_k(\ra)}^2
                              \ll V'\sum_\ra|a_\ra|^2 .
\]
\end{lem}

Here primitivity is unnecessary. The proof in the cited lemma
enlarges the dual sum to a full annulus. The nonconstant
angular harmonics of order at most $2V$ save a fixed power
of $V'$ by the third derivative test away from the zeros of
$\sin(3\arg z)$, and by comparison with an integral for
orders $\le (V')^{1/4}$. The absolute row sums of the resulting
Gram matrix give the assertion.

\begin{lem}\label{lem:prime}
Let $\Psi((z))=\chi(z)e^{ik\arg z}$ be nonprincipal on
ideals prime to $m$, with $\chi$ a character of the units
modulo $m\le R^C$, $|k|\le ZR^C$, and the product trivial on
the four units of $\OO$. For $L/\ell^{16}\le\log P\le L/\ell^{12}$
and $P<P'\le 2P$,
\[
  \sum_{\substack{P<\NN\rp\le P'\\ \NN\rp\text{ a split prime}}}
                              \Psi(\rp)\ll_{C,A} P L^{-A}
                               \qquad(A>0).
\]
\end{lem}

\begin{proof}
We detail the change in uniformity from \cite[Lemma 10.4
and Appendix]{Roots}. There the modulus was at most a fixed
power of $\ell$. For fixed $B_0>18$ and $A_0>0$ the same
zero-free strip
\[
   \Re s\ge1-\delta/10,\qquad |\Im s|\le 2L^{A_0},
                \qquad \delta=\ell^{B_0}/L
\]
holds here. For nonzero type, the argument in that appendix
already allows absolute type up to $X^2$. In its lattice sum
of radius $S$ we have $\log S\ge L/(2\ell^{B_0+2})$.
When the oscillation parameter is at most $S^{1/4}$, the
boundary and gradient cost is $O(m^2 S^{5/4})$.
For larger parameters the Taylor degree is
$j\ll\ell^{B_0+2}$, so $\log(m^j)\ll\ell^{B_0+3}$ is smaller
than $\log S$ divided by any fixed power of $\ell$.
This absorbs the losses in the leading coefficient, in
incomplete blocks and in the Taylor remainder in the proof
there. The bound by a fixed power of $L$ on the disk
of radius $\ell^{B_0+2}/(2L)$ is therefore unchanged.
For type zero the finite conductor has norm at most
$m^2=L^{o(1)}$, which suffices for the convexity bound on
that disk. For a real primitive character the lower bound
$\gg1/m$ at one from Lemma~\ref{lem:smallL} and the derivative
bound $O((m+1)^{O(1)})$ in a fixed neighbourhood exclude
a zero within $2L^{-1/5}$ of one. Removed Euler factors
are nonvanishing there. These are all uses of the modulus
in the strip argument.

As in \cite[Lemma 10.4]{Roots}, logarithmic differentiation
on disks of radius $\delta/12$ about real part $1+\delta/40$
gives $O(L^3)$ for the logarithmic derivative on
$\Re s=1-\delta/100$, $|\Im s|\le L^{A_0}$, and up to
$1+1/L$ on the right. Smooth the von Mangoldt sum over
ideals at relative scale $L^{-B_1}$ with $B_1>A+5$.
The cost at the two ends is $O((P L^{-B_1}+\sqrt P)L)$ by
the disk count. The Mellin transform in the normalized
variable is $\ll_j L^{jB_1}(1+|\Im s|)^{-j}$ in the strip
used. Move the integral from $1+1/L$ to the indicated line
up to height $L^{A_0}$ with $A_0>2B_1+A+12$. The tails
and horizontal sides are admissible by the bound with $j=2$,
and the new line costs
\[
      \ll P L^{A_0+3}\exp(-\ell^{B_0-16}/100).
\]
Prime powers and degree-two primes cost $O(\sqrt P L^2)$.
Partial summation gives the lemma.
\end{proof}

%% file: extraction.tex
\section{Choosing a prime range at each frequency}\label{sec:extraction}

\begin{proof}[Proof of Proposition~\ref{prop:angle}]
First split the residue into classes modulo $m_1=5m$.
The four units are distinct modulo $m_1$. Fix the part
$\rd$ of $(z)$ above the primes of $m_1$ and write
$(z)=\rd\ra$, with $\ra$ primitive and prime to $m_1$.
For $d_0=\NN\rd$ the sign contributes $f(d_0)$,
and $G$ is unchanged, since all its primes exceed $m_1$.

Write $k=k_0+4r$, $0\le k_0<4$. Fix a generator of $\rd$.
For a generator $u$ of $\ra$, the condition on $z$ is
a function of $u\bmod m_1$ in the unit group there.
Sum over the four choices of $u$ generating $\ra$,
once each. Character expansion of the residue condition
and summation over the four associates give a factor four
for those characters for which
$\chi(u)e^{ik_0\arg u}$ is one on units of $\OO$,
and zero for all others. Apart
from a factor of bounded modulus we obtain sums of the
form
\[
    \sum_{\NN\ra\in I/d_0} W(\NN\ra)\Psi_r(\ra),\qquad
       \Psi_r((u))=\chi(u)e^{ik_0\arg u}\xi_r((u)).
\]
The cost in the Euclidean norm over frequencies is at most
$O(m_1^2)$ per $\rd$. This argument works even when the
given residue is a nonunit.

Set $T_0=2ZR^C$. By \eqref{eq:ordinary} each such sum has
Euclidean norm over $|r|\le T_0$ bounded by
$O(Y/d_0+\sqrt{T_0Y/d_0})$. The inequality
\[
       \sum_{\rd}d_0^{-1/2}
          \le\prod_{p\mid m_1}(1-p^{-1/2})^{-2}\ll R^{O_C(1)}
\]
therefore disposes of $d_0>R^E$ with any required precision
by taking $E$ large, since $T_0/Y=R^{O(1)}/K$.
There are at most $O(R^E)$ remaining ideals. By dyadic
subdivision we are reduced to a norm interval $(V,bV]$,
$1\le b\le2$, $YR^{-C'}\le V\le YR^{C'}$, with $C'$ fixed.
Endpoint conventions cost at most the two circles, with
$O(\sqrt V)$ points each, covered by \eqref{eq:ordinary}.
We seek $O(V R^{-A'})$ for any prescribed $A'$ in Euclidean
norm. We may enlarge $B$ in terms of $A'$.

\subsect{The principal term}
Here $k_0=r=0$ and $\chi$ is trivial. By inclusion-exclusion
in three variables it suffices to exclude any union of the
three ranges, together with the primes of $m_1$. Before
exclusion the series of $f(\NN\ra)$ on primitive ideals is
$\zeta_{\Q(i)}(s)^{-1}H_f(s)$, where $H_f$ has absolutely
convergent Euler product in $\Re s>1/2$. In fact, writing
$x=p^{-s}$, the local factors of the original series at
a split prime are $(1-x)/(1+x)$ for $\lambda$ and $1-2x$
for $\mu$. At inert primes they are one, and at two
$1-x$. Compare their linear terms with those of the inverse
zeta function. Multiply $H_f$ by the inverses of the excluded
local factors and denote the resulting coefficients by $h(a)$.
At $\sigma=1-\ell^{11}/L$ we have
\[
               \sum_a |h(a)|a^{-\sigma}\le L^{O(1)}.
\]
Indeed $p^{1-\sigma}\le e^{1/\ell}$ on the excluded primes,
the smallest split prime is five, and Mertens' estimate
bounds the logarithm of the product by $O(\ell)$.
In the convolution with the ideal M\"obius function,
$a>\sqrt V$ costs $\ll V L^{O(1)}e^{-c_0\ell^{11}}$
by counting ideals, for a constant $c_0>0$. For smaller
$a$ use the classical prime number theorem with remainder
for the inverse of $\zeta(s)L(s,\chi_4)$, where $\chi_4$
is the nonprincipal character modulo four. Equivalently
convolve $\mu$ with $\mu\chi_4$ by the hyperbola method
and use the usual fixed-modulus M\"obius bound with any
power of the logarithm at lengths $\ge V^{1/4}$.
This handles the principal term.

\subsect{A power estimate}
We recall the argument of \cite[Section 11]{Roots}.
Let $P(r)$ be a sum of $\xi_r$ over prime ideals of split
prime norm in $(D_0,2D_0]$, $D_0\ge2$, and $U(r)$ a sum
over primitive ideals up to norm $V_0$. Allow coefficients
of modulus at most one independent of $r$ in both sums.
For $j\ge1$ integral and $Z'=D_0^j V_0\ge T_0$ we have
\begin{equation}\label{eq:power}
  \sum_{|r|\le T_0}|P(r)^j U(r)|^2
       \ll (Z')^2\exp(C_0 j\log(2j))(1+j\log(2D_0))^2
\end{equation}
with an absolute $C_0$.

Write a product as $\rb\rr=(a)\rv$ with $\rb$ the
product of the $j$ primes, $\rr,\rv$ primitive and $a>0$
integral. Multiplication by $\bar\rb$ and primitivity of
$\rr$ give $a\mid\NN\rb$. The number of distinct prime
ideals in the chosen range dividing $(a)$ is $O(j)$.
If $\nu$ counts such prime divisors, the coefficient
at $(a)\rv$ is bounded in modulus by $(C_1j+\nu(\rv))^j$,
since the ordered primes determine $\rr$. For every $M\ge1$,
$\sum_{\NN\rv\le M}\exp(\nu(\rv))\ll M$ by expanding
in divisors and summing their multiples, using the bounded
reciprocal sum on a dyadic prime range. Hence the sum of
the squares of the coefficient bounds over these $\rv$
is $\ll M(C_2j)^{2j}$ by the exponential series.
Group together the terms for fixed $\rv$ using
$\xi_r((a))=1$. Cauchy's inequality with weights $1/a$
bounds the sum of the squared grouped coefficients by
\[
    \ll \left(\sum_{a\le (2D_0)^j}1/a\right)
          \sum_{a\le (2D_0)^j} a\,\frac{2^jZ'}{a^2}(C_2j)^{2j}.
\]
Apply \eqref{eq:ordinary} up to norm $2^jZ'$.

\subsect{Three identities for the same sum}
Denote the remaining sum over $\ra$ by $S(r)$ and henceforth
omit the principal frequency if present. In each range
$\PP_i$ separately cut the logarithms into intervals of
length $R^{-F}$ except possibly the last. For a piece
starting at $\log D$, let $P_D(r)$ sum $\Psi_r$ over
the prime ideals with norms in this piece. Write
$w_i(\rr)$ for the number of distinct prime ideal divisors
of $\rr$ with norm in $\PP_i$. Let $U_D(r)$ sum $\Psi_r(\rr)$
on primitive ideals prime to $m_1$, of norm in $(V/D,bV/D]$,
with at least one divisor from each of the other two ranges,
with coefficient
\[
                       \frac{-f(\NN\rr)}{1+w_i(\rr)} .
\]
Then for each $i$ and any required $A''$, with $F$ and
then $B$ sufficiently large,
\begin{equation}\label{eq:three}
         \norm{S-\sum_D P_D U_D}_2\ll V R^{-A''}.
\end{equation}
Each use is a Ramar\'e identity with a different choice
of prime. All three presences have been imposed at the
start, so no estimate for a missing prime is needed here.

Indeed, outside the two boundaries of relative thickness
$O(R^{-F})$ and multiples of squares of the extracted primes,
a primitive product has the correct sign and each of its
$w_i$ possible choices receives weight $1/w_i$.
Even at repetitions the total absolute weight is at most
one, since the denominator is at least the number of
distinct choices. Boundaries cost $O(V R^{-F}+\sqrt V)$
ideals, and squares cost $O(V/P_{\min})$ with $P_{\min}$
the lower prime cutoff of the first range. Use
\eqref{eq:ordinary} for these errors. A nonprimitive
product necessarily has the form $(p)\rv$ with $\rv$
primitive and at most two choices for each $p,\rv$.
For fixed $p$ its Euclidean cost by \eqref{eq:ordinary}
is $O(V/p^2+\sqrt{T_0 V}/p)$, since $\xi_r((p))=1$.
Summing uses $\sum_{p\le 2V}1/p\ll\ell$ and
$T_0/V\ll R^{O(1)}/K$. This proves \eqref{eq:three}.

\subsect{The choice}
Take a fixed $\alpha>0$ with $4\alpha<\eta$ in
Lemma~\ref{lem:sparse} and $\alpha<1/10$.
If every piece of $\PP_1$ has $|P_D(r)|\le D^{1-\alpha}$,
use the first identity. Since $D\le L^{1/40}$,
\eqref{eq:ordinary} gives $\norm{U_D}_2\ll V/D$.
Summation over $O(\ell R^F)$ pieces saves the required
power by the lower cutoff of $\PP_1$.

Suppose some piece $D_0$ of $\PP_1$ fails but every piece
of $\PP_2$ satisfies $|P_D(r)|\le D^{1-2\alpha}$. Use
the second identity. For $j=\lceil\log D/\log D_0\rceil$
bound the summand in modulus by
\[
    D^{1-2\alpha}D_0^{-j(1-\alpha)}|P_{D_0}(r)^j U_D(r)|.
\]
For each pair of pieces \eqref{eq:power} with $V_0=2V/D$
bounds the squared norm divided by $V^2$ by
\[
       \exp\{-2\alpha\log D+2\alpha\log D_0+
                                  O(j\log(2j)+\ell)\}.
\]
Here $\log D\ge\ell^2$ and
$j\log(2j)\ll(\log D)\log\ell/(B\log R)$ for $G_B$,
with $o(\log D)$ for $G_*$. Thus we can sum even over
all pairs of pieces after fixing $B$ large enough.

Finally the set where a piece of $\PP_2$ fails has
cardinality at most $V^{4\alpha+o(1)}$. This follows from
\eqref{eq:power} with $U=1$, $V_0=1$ and
$j=\lceil\log V/\log D\rceil$ by dividing by $D^{2j(1-2\alpha)}$
and summing over the pieces. Here $j\log(2j)=o(\log V)$
and $D=V^{o(1)}$. On this set use the third identity.
Lemma~\ref{lem:sparse} gives $\norm{U_D}_2\ll V/D$ there
because $V/D=V^{1-o(1)}$ and $T_0\le V$.
Lemma~\ref{lem:prime} gives $|P_D(r)|\ll_M D L^{-M}$
for every fixed $M$, absorbing the $O(LR^F)$ pieces.
The errors in \eqref{eq:three} are used only once per
range, by partitioning the frequencies into the three
cases before estimating the products. This proves
\eqref{eq:angle}.
\end{proof}

%% file: pairs.tex
\section{Two long columns with a small angular separation}\label{sec:pairs}

We first allow the determinant of two long columns to vary.
For primitive $w,w'\in\OO$ put
\[
  d_1=Q(w),\qquad d_2=Q(w'),\qquad M=w\cdot w',
                       \qquad j=\det(w,w').
\]
Here and below $w\cdot w'=\Re(w'\bar w)$. We sum over
all associates.

\begin{lem}\label{lem:pairs}
Let $\Phi$ be smooth, with its first three variables
in a fixed compact subset of $(0,\infty)^3$ on the support,
and the absolute value of the last one between $R^{-C}$
and $R^C$. Suppose its derivatives, including order zero,
are $R^{O(1)}$ at each fixed order. With any restriction
on $w,w'$ modulo $m\le R^C$ we have for every fixed $A>0$
\[
   \sum_{w,w'} W(d_1) W(d_2)
           \Phi(d_1/Y,d_2/Y,M/Y,j/K)\ll_A KY R^{-A}.
\]
\end{lem}

\begin{proof}
Put $\gamma=\arg w'-\arg w$ in $(-\pi,\pi]$.
For $x_i=d_i/Y$, the last two arguments are exactly
\[
              \sqrt{x_1x_2}\cos\gamma,\qquad
              Z\sqrt{x_1x_2}\sin\gamma .
\]
The condition $M>0$ selects the branch about zero.
Thus $|\gamma|\ll R^C/Z$ on the support, and at fixed
$x_1,x_2$ we have a smooth test of $Z\gamma$ with derivatives
$R^{O(1)}$, also in the $x_i$. We can use a fixed compact
enlargement for the $x_i$. Freeze them in intervals of length
$R^{-E}$ with $E$ large. The resulting total error is
$O(KYR^{-A})$. Indeed there are $O(KR^C)$ possible
determinants, with $O(Y)$ pairs for each one. Once $w$
is given, $w'$ lies on a line with spacing $|w|\asymp\sqrt Y$.

For each choice of intervals and residues expand the test in
$\gamma$ with period $2\pi$. Its coefficient of index $k$
is bounded, at any fixed order $s$, by
\[
                   \ll_s Z^{-1} R^{O_s(1)}(1+|k|/Z)^{-s}.
\]
In each term the two vector sums are separate. On
$|k|\le ZR^{E'}$ apply Cauchy's inequality and
Proposition~\ref{prop:angle}. In the tail use
\eqref{eq:ordinary} on blocks of $\lfloor Z\rfloor$ indices
and take $s=3$. Choose $E'$ large enough to absorb the
intervals, residues and derivative costs in this tail,
then request enough precision in \eqref{eq:angle} on the
remaining frequencies. Since $Y^2/Z=KY$, this proves the
bound.
\end{proof}

%% file: step.tex
\section{The congruence imposed by the step}\label{sec:step}

\begin{prop}\label{prop:step}
Let $1\le |h|\le R^C$, $a\in\OO/m\OO$, $m\le R^C$.
Take a smooth function $F$ supported in a fixed compact
subset of $(0,\infty)^2$, with derivatives $R^{O(1)}$ at
each fixed order including zero. For primitive vectors $v,w$
and any $A>0$ we have
\begin{equation}\label{eq:step}
  \sum_v\abs{\sum_{\substack{\det(w,v)=h\\w\equiv a\bmod m}}
      W(Q(w))F\left(\frac{Q(v)}{Y_0},\frac{w\cdot v}{Z}\right)}
                         \ll_A Z R^{-A}.
\end{equation}
\end{prop}

\begin{proof}
We can take $h>0$ by conjugation. For a primitive $v$
the solutions on the line are a coset of $\Z v$.
The given residue, if attained, cuts out a coset of
$m\Z v$. After Cauchy's inequality enlarge the sum of
squares to
\begin{equation}\label{eq:enlarge}
 \sum_{v\ne0}\ \sum_{\gamma\in\OO/(m\Z v)}
 \abs{\sum_{\substack{w\ \mathrm{primitive},\ \det(w,v)=h\\w\in\gamma}}
      W(Q(w))F\left(\frac{Q(v)}{Y_0},\frac{w\cdot v}{Z}\right)}^2.
\end{equation}
Now $v$ need not be primitive. Since $O(Y_0)$ vectors occur
in \eqref{eq:step} and $Y_0Y=Z^2$, it suffices to bound
\eqref{eq:enlarge} by $O_{A'}(Y R^{-A'})$ for any $A'$.

\subsect{Keeping the exact step}
The two long vectors are $w$ and $w'=w+kv$ with $m\mid k$,
$|k|\ll K$. For each $k$ write $v=g v_0$ with $v_0$ primitive,
so $g\mid h$. There are $O(Y_0/g^2)$ choices for $v_0$
and $O(1+Kg)$ choices for $w$, using the spacing $|v_0|$.
The cost in pairs for one $k$ is $O(Z\sum_{g\mid h}1/g)$.
Discard the diagonal and use a smooth cutoff to remove
$|k|\le KR^{-E}$ with transition ending at $2KR^{-E}$.
The estimate just obtained pays for this with any required
precision by taking $E$ large. By conjugate symmetry take
$k>0$.

For each remaining $k$ the conditions are exactly
\begin{equation}\label{eq:cong}
            \det(w,w')=hk,\qquad w'\equiv w\bmod k.
\end{equation}
Indeed $v=(w'-w)/k$ is admissible in \eqref{eq:enlarge}
regardless of its content. In the notation of
Section~\ref{sec:pairs}, $d_1,d_2,M\asymp Y$, since both
scalar products with $v$ are positive and comparable to $Z$,
and both determinants are $h$. For $\tau=k/K$ we have
\begin{align*}
 \frac{Q(v)}{Y_0}&=\frac{d_1+d_2-2M}{Y\tau^2},\\
 \frac{w\cdot v}{Z}&=\frac{M-d_1}{Y\tau},\qquad
 \frac{w'\cdot v}{Z}=\frac{d_2-M}{Y\tau}.
\end{align*}
Use these formulas to define the test even upon relaxing
the congruence. Insert smooth cutoffs on $d_1/Y,d_2/Y,M/Y$
equal to one on the original support and supported in
a fixed compact subinterval of $(0,\infty)$. The resulting
test of these three variables and $\tau$ has derivatives
$R^{O(1)}$ at each order.

\subsect{Projecting the congruence}
For primitive $w,w'$ of determinant $hk$ there is exactly
one $b\in(\Z/k\Z)^\times$ with $w'\equiv bw\bmod k$.
Complete $w$ to a unimodular basis and use primitivity of
$w'$ to see this even when $(h,k)>1$. Put
\[
  g_k=(4,k),\qquad H_k=\ker\big((\Z/k\Z)^\times\to
                                           (\Z/g_k\Z)^\times\big).
\]
In the character expansion
$\ind_{b=1}=\varphi(k)^{-1}\sum_{\chi\bmod k}\chi(b)$
the characters trivial on $H_k$ contribute
\begin{equation}\label{eq:residual}
      \frac{\varphi(g_k)}{\varphi(k)}\ind_{w'\equiv w\bmod g_k}.
\end{equation}
These characters are exactly those for which the character
$\chi\circ\NN$ of ideals prime to $k$ is principal. Every
unit norm modulo $k$ belongs to $H_k$ since odd Gaussian
norms are one modulo four. Conversely each element of $H_k$
lifts to a unit class modulo $[4,k]$ equal to one modulo
four. By Dirichlet's theorem this class contains a split
prime, hence an ideal norm.

For every other character apply Proposition~\ref{prop:move}
to
\[
                        w'\bar w=M+ihk
\]
at scale $Y$, with Gaussian multiplier $d=1$ and modulus
$k$. A move replaces $(w',w)$ by $(\pi w',w/\bar\pi)$,
so it sends $b$ to $pb\bmod k$. The sign product is
unchanged. Even for $\mu$ the condition of being zero
is unchanged, since the movable prime occurs just once.
The two tests $G$ are constant as the movable range
\eqref{eq:movable} is disjoint from all three prime ranges.
Consequently the multiplier in \eqref{eq:move} is the
nonprincipal $\chi(p)$ with $\sigma=1$. At fixed $k$
we can eliminate $d_1$ by $d_1d_2=M^2+h^2k^2$ and use
the smooth test in $M/Y$ and $\log(d_2/Y)$ allowed at the
end of Section~\ref{sec:phases}.
The bound per character is $Y L^{-\delta_0+o(1)}$.
Averaging over the characters and summing over $O(K)$
steps still gives $O_{A'}(Y R^{-A'})$, since
$1/20<\delta_0$.

\subsect{Summing the residual expression}
Use
\[
                \frac1{\varphi(k)}
                  =\frac1k\sum_{b\mid k}\frac{\mu^2(b)}{\varphi(b)}
\]
where $b$ now denotes a divisor. The terms $b>R^{E'}$
in \eqref{eq:residual} cost
\[
       \ll Y R^{O(1)}(1+E\log R)
                       \sum_{b>R^{E'}}\frac1{b\varphi(b)}
\]
by counting $O(Y)$ pairs for each determinant and summing
$1/k$ over the allowed multiples of $b$. Choose $E'$ large,
using $\varphi(b)\gg\sqrt b$. For each smaller $b$ put
$j=\det(w,w')$. The requirements $k=j/h$ integral,
$m\mid k$, $b\mid k$, the class of $k$ modulo four and
the congruence in \eqref{eq:residual} are all read modulo
$4hmb$. The factor $1/k$ is $K^{-1}$ times $1/\tau$,
with $\tau=(j/K)/h$. Lemma~\ref{lem:pairs} applies since
the support keeps $\tau$ away from zero by a power of
$R^{-1}$. Its bound, with precision chosen after $E'$,
pays also for the sum over $b$ and for all residue conditions.
This completes the proof of \eqref{eq:step}.
\end{proof}

%% file: applications.tex
\section{Cancellation at a prescribed determinant}\label{sec:applications}

We now have both operations needed for \eqref{eq:incidence}.
The first changes the norm interval. The second sums over
the line once the interval has moved.

\begin{thm}\label{th:det}
Use \eqref{eq:scales}, fix $0\ne d\in\OO$ and suppose
$1\le |h|\le R^C$. Sum over the solutions of
$dz\bar w=n+ih$, $n>0$, with $z,w$ primitive. Let $F$
be a smooth test of
\begin{equation}\label{eq:test}
          n/Z,\qquad x=\log(Q(z)/Z),\qquad \arg z\bmod 2\pi,
\end{equation}
which may also depend on $z,w\bmod m$, $m\le R^C$.
The first variable lies in a fixed compact subinterval
of $(0,\infty)$ on the support. The second lies in an
interval of bounded length centred at $u$, $|u|\le C\log R$.
At every fixed order including zero the derivatives are
$R^{O(1)}$, uniformly in the residues. For $f_1,f_2$ each
equal to $\lambda$ or $\mu$ the following estimates hold.
\begin{enumerate}
\item For $v=z$ or $w$,
\begin{equation}\label{eq:onecol}
    \sum_n\abs{\sum_{z,w\ \mathrm{at}\ n}F f_1(Q(v))}
                      \ll Z L^{-\delta_0+o(1)} .
\end{equation}
\item For every $A>0$ we have
\begin{equation}\label{eq:twocol}
    \sum_{n,z,w} F f_1(Q(z))f_2(Q(w))\,\mathcal B
                      \ll_A Z R^{-A}
\end{equation}
if $\mathcal B$ prescribes $G=1$ on either column and
may also prescribe the value of $G$ on the other one.
As before, for $G_B$ we take $B$ sufficiently large.
\item If $u$ is bounded and $|F|\le1$, then
\begin{equation}\label{eq:nocol}
    \sum_{n,z,w} F f_1(Q(z))f_2(Q(w))
                         \ll Z(\log R/\ell)^2 .
\end{equation}
\end{enumerate}
\end{thm}

\begin{proof}
Separate the residue classes, average the tests over the
four simultaneous unit rotations, and expand in the angle
and as in \eqref{eq:action}. There are $R^{O(1)}$
residue terms. For the angular expansion up to $|l|\le L^2$
the coefficients and the necessary derivatives in the other
variables have the extra bound $(1+|l|)^{-2}$ by integration
by parts. The tail costs $O(Z L^{-2+o(1)})$ by
Lemma~\ref{lem:inventory}. This choice of truncation retains
the power of $L$ in the first assertion. Apply the last
paragraph of Section~\ref{sec:phases} to the dependence on
$n/Z$. The resulting characters are exactly of the form
\eqref{eq:psi}. A single sign gives $\sigma=-1$ in
\eqref{eq:move}, which proves \eqref{eq:onecol}.
Two signs give $\sigma=1$. The conditions in $\mathcal B$
are constant throughout each group. Thus all nonprincipal
terms in \eqref{eq:twocol} satisfy the same bound as
\eqref{eq:onecol}.

Assume $G(Q(w))=1$. For the principal term the angle
has disappeared and the residue weight is invariant under
\eqref{eq:action}. Use \eqref{eq:movedifference} to
replace $x$ in the test by $x+u+\log K$.
The support now has $Q(z)\asymp Y_0$, $Q(w)\asymp Y$.
Only at this point separate the invariant residue weight
back into individual residue classes of $z,w$. For fixed
$z$, take outside the inner sum all the weights depending
only on $z$, then use absolute values. Put
\[
          g=\gcd(\Re(dz),\Im(dz)),\qquad v=dz/g .
\]
Then $g\mid h$ and $g\mid D=Q(d)$, the latter by multiplying
by $\bar d$ and using primitivity of $z$. Now
\[
       \det(w,v)=h/g,\qquad n=g\,w\cdot v,\qquad
                 Q(z)=g^2 Q(v)/D .
\]
For each of finitely many $g$ the map $z\mapsto v$ is
injective. Enlarge the outer sum to all primitive $v$.
The translated test in these variables has fixed compact
support in $Q(v)/Y_0$ and $(w\cdot v)/Z$, and the derivatives
required in Proposition~\ref{prop:step}. Apply that proposition
with enough precision to sum over all residue classes.

To put the condition on $z$ instead, interchange $z,w$,
replace $d$ by $\bar d$ and $h$ by $-h$. The relations
\[
     Q(w)=\frac{n^2+h^2}{D Q(z)},\qquad
     \arg w=\arg d+\arg z-\atan(h/n)\pmod {2\pi}
\]
preserve the test conditions with a possible change in $C$.
This proves \eqref{eq:twocol}.

For \eqref{eq:nocol} use \eqref{eq:twocol} with $G_B$
on the union of the two allowed sets, using disjoint cases.
We estimate the omitted pairs next. Take $B>C+2$ as well.
All primes tested are prime to $hD$. The order of choices
matters. The fixed support and derivative bounds determine
the accuracy needed in \eqref{eq:step}. This fixes the
step and divisor cutoffs, then the angular accuracy and
residue moduli in Lemma~\ref{lem:pairs}. Only afterwards
is $B$ fixed in Section~\ref{sec:extraction}.

\subsect{Cost of two missing prime divisors}
We give the count that finishes \eqref{eq:nocol}, keeping
track of a local factor needed for the Farey application.
Use columns $w,dz$ of determinant $h$. For an upper bound
drop the restrictions that the second column be divisible
by $d$ and have primitive quotient. At the tested primes
the conditions on its norm are unchanged. In a box as in
\eqref{eq:box}, at each additional prime $p$ from the
ranges, both columns are locally uniform nonzero vectors
modulo $p$, individually. This follows by the transitive
action of determinant-one matrices. Two of the $p+1$
directions have zero norm. Conditional on the first column
the second is uniform on the affine line of determinant
$h$. At most two points of that line have zero norm.
Thus a specified norm is divisible by $p$ with probability
$2/(p+1)$, and the union for the two norms has probability
$4/p+O(p^{-2})$. These local probabilities multiply over
primes, independently of any prescribed classes at coprime
moduli, in the main term of \eqref{eq:box}.

If neither column has $G_B=1$, then either both miss
$\PP_1$ or one misses $\PP_2$ or $\PP_3$. The main term
multipliers for the respective upper bounds are
\begin{equation}\label{eq:absence}
  \prod_{p\in\PP_1}(1-4/p+O(p^{-2}))\ll_B(\log R/\ell)^2,
  \qquad
  \prod_{p\in\PP_i}(1-2/(p+1))\ll\ell^{-4}\quad(i=2,3),
\end{equation}
by Mertens' theorem in progressions modulo four. Here
$\PP_1$ uses the cutoff $B\log R$. In each use of the
product take the upper Bonferroni inequality through an
even order near $\ell^2$. The sum of the probabilities
in a range is $O(\log\ell)$, so the factorial remainder
is $O_M(L^{-M})$ for every fixed $M$. The product of
the primes in any term is $X^{o(1)}$ as the largest
logarithm is $L/\ell^{12}$. Even summing over all such
products and residue classes costs only $X^{o(1)}$
in the errors of \eqref{eq:box}. For bounded $u$,
finitely many boxes with the first entry $\asymp\sqrt Z$
after simultaneous rotations and the other entries
$O(\sqrt Z)$ cover the region. Their total volume in
\eqref{eq:box} is $O(Z)$. This proves \eqref{eq:nocol}.
\end{proof}

%% file: observations.tex
\section{How to recognize an entire block}\label{sec:observations}

\begin{proof}[Proof of Theorems~\ref{th:observations} and \ref{th:farey}]
Fix the desired precision $X R^{-A}$, increasing $A$ to
at least four. Write $c=R^{-A}$. Discard the blocks with
either endpoint denominator less than $cN$ at cost $O(c^2 X)$
by counting fractions. With $w=v_i$ and $z=v_{i+j}$ write
$h=\det(w,z)$. Each elementary interval occurs in at
most $j$ of the intervals between the endpoints, so
\[
          \sum_{i\le M-j} h
          \le N^2\sum_{i\le M-j}
                   (a_{i+j}/q_{i+j}-a_i/q_i)\le jX .
\]
We can therefore also discard $h>R^{A+2}$.

\subsect{Recovering the intermediate fractions}
Fix $h$ and the unique $b\bmod h$ with $z\equiv bw\bmod h$.
It is a unit since $z$ is primitive. At $h=1$ there is
just one class. The intermediate vectors are precisely
the primitive integral vectors of the form
\begin{equation}\label{eq:inside}
       v=\frac{a w+b' z}{h},\qquad
       a,b'\in\Z_{>0},\qquad a q_i+b' q_{i+j}\le hN .
\end{equation}
Indeed $a=\det(v,z)$ and $b'=\det(w,v)$. In a unimodular
basis beginning with $w$ the coordinates of $z$ are
$(b_0,h)$ with $b_0\equiv b\bmod h$. It follows that
integrality and primitivity of $v$ are equivalent to
\[
             h\mid a+b'b,\qquad
             \gcd((a+b'b)/h,b')=1
\]
for any lift of $b$. Both coefficients in \eqref{eq:inside}
are at most $h/c$. Their ordered list is determined by the
inequalities and the signs of the determinants of the
coefficient pairs. There must be exactly $j-1$ such vectors.
Their residues modulo $m$ are read from $w,z$ modulo $hm$.
Thus the number of residue cases is polynomial in $R$,
regardless of how many possible lists of residues occur
in the definition of $B_i$.

\subsect{Approximating the observation}
Use the three real coordinates
$q_i/N,a_i/N,q_{i+j}/N$ and the determinant equation for
the fourth coordinate. Cut into boxes of side $R^{-E}$,
with $E$ large in terms of $A$. For given residues,
the only changes in the list are at lines
$a q_i+b'q_{i+j}=hN$ of \eqref{eq:inside}, in addition
to the endpoints of the allowed denominator and slope
intervals. The slopes differ by $O(R^{O_A(1)}/X)$.
For boxes meeting any of these boundaries, even with
a fixed enlargement, the total number of pairs is
\begin{equation}\label{eq:edge}
                  O_A(X R^{O_A(1)-E}+N R^{O_A(1)}).
\end{equation}
For a line in the denominators, fix one denominator and
count the other in the resulting strip. At fixed denominators
the number of numerators is $O(h+1)$ since the common
divisor of the denominators divides $h$, and the first
numerator belongs to a single residue class modulo the
first denominator divided by that divisor. For a slope
boundary count the primitive first columns in the strip,
then use the spacing $|w|\ge cN$ of possible second columns.
The number of boundaries, determinants and residues is
$R^{O_A(1)}$, which proves \eqref{eq:edge}.

On all other boxes each normalized intermediate coordinate
varies by $O(R^{O_A(1)-E})$ by \eqref{eq:inside}. The
fourth endpoint coordinate satisfies the same estimate by
the determinant equation. The Lipschitz bound is for the
maximum norm, so it incurs no further dimension factor.
There are $O(X R^{O_A(1)})$ pairs even before the rank
restriction by counting first columns and using the spacing
again. We may therefore replace the entire test, including
the rank condition, by a smooth function of the three
coordinates for each pair of residues. To do so define
it on real triples by the same rules using the fixed
residues, set it to zero outside the required region, and
convolve with a nonnegative smooth kernel of mass one and
radius $R^{-E}$. Evaluation on intermediate vectors only
occurs when their normalized coordinates belong to the
unit cube. The error is admissible by the preceding bounds
and the derivatives are $R^{O(1)}$ at each order.

On this enlarged support $n=w\cdot z$ and $Q(z)$ divided
by $X$, as well as their reciprocals after normalization,
are bounded by powers of $R$. Take smooth dyadic partitions
in $n\asymp Z$ and $Q(z)\asymp e^u Z$ with $|u|\ll_A\log R$.
Since $z\bar w=n+ih$, the smooth test is a function of
\eqref{eq:test} with the required derivative bounds. There
are $R^{O_A(1)}$ choices in total. For the single sign we may multiply by an arbitrary factor
of modulus at most one depending on $n,h$. All discarded
terms and approximation errors were bounded in absolute
value and the phase is constant inside the absolute value
of \eqref{eq:onecol}. Choosing it separately to make each
group's contribution nonnegative proves \eqref{eq:single}. For the product
of signs, \eqref{eq:twocol} treats all pairs where at least
one column has $G_B=1$. Request enough precision to sum
over all choices, then take $B$ sufficiently large and
greater than $A+2$.

\subsect{Counting the missing pairs at the specified rank}
We must avoid paying the error in \eqref{eq:nocol} once
for every $h$. Return to the boxes, keeping only the rank
condition and fixing $h$ and $b\bmod h$. Away from the
boundary boxes this condition is constant. Require $w$
primitive and $z\equiv bw\bmod h$. These conditions imply
that $z$ is primitive, since any common prime of its
coordinates divides $h$ and $b$ is a unit there.
For each such $b$ the main term in \eqref{eq:box} is
the volume $|I_c|\,|I_u|\int_{I_a}\dd x/x$ times
$1/(h\zeta(2))$. Indeed the number of possible classes of
the primitive first column is $h^2\prod_{p\mid h}(1-p^{-2})$,
and the second class is determined.

All sieving primes are prime to $h$. By \eqref{eq:absence}
the bound for pairs missing the required divisors on
both sides multiplies this last main term by
$O_B((\log R/\ell)^2)$. The summed errors in the box
counts are $O(X^{3/4+o(1)})$. Finally, the sum of the
main terms \emph{before sieving} in the retained boxes
is $O(X)$. To see this, apply \eqref{eq:box} to precisely
these boxes without the sieve. Each counted pair occurs
at the required rank and there are at most $M$ such pairs.
This argument keeps the two powers of $\log R/\ell$ even
when $j$ grows. Together with \eqref{eq:edge} this proves
\eqref{eq:double}.

To obtain the fixed power in the single-sign assertion,
suppose that for every sufficiently large integer $b$ there
are arbitrarily large $X$ violating that assertion with
$\kappa=1/b$. Pick one such $X_b$ for each $b$ in increasing
order with $L_b^{1/b}\ge\ell_b$, where $L_b=\log X_b$,
$\ell_b=\log L_b$. Take $R=L_b^{1/b}$ there and $R=\ell$
elsewhere. This is an allowed sequence. Now \eqref{eq:single}
with $A=2$ contradicts the choice of $X_b$, since $R\to\infty$.

For Liouville signs expand
$\ind_{\epsilon_i=s,\,\epsilon_{i+j}=t}
=(1+s\epsilon_i)(1+t\epsilon_{i+j})/4$.
Since $M-j\sim3X/\pi^2$, the two bounds give both the
weighted conclusion and \eqref{eq:four}.
\end{proof}

\par\penalty-400
\subsect{Products along a block}
Each longer block also gives a product of values of one
fixed quadratic. Put
\[
  P_{i,r}=\prod_{s=0}^{r-1}(n_{i+s}^2+1),\qquad P_{i,0}=1 .
\]
Then $\lambda(P_{i,r})=\epsilon_i\epsilon_{i+r}$ by
\eqref{eq:opening}, including any repeated values of $n$.
In particular $\lambda(P_{i,j})$ takes each sign with
limiting frequency $1/2$ over $i$ for $1\le j\le R$.

\begin{cor}\label{cor:prefix}
Let $1\le H\le R$ and $|u_r|\le1$ for $0\le r<H$.
Let $\rho_i$ be a complex number of modulus one given by
an observation on the consecutive pair $v_i,v_{i+1}$
as in Theorem~\ref{th:observations}. With the empty
product equal to one, we have
\[
 \frac1{M-H+1}\sum_{i\le M-H+1}
 \abs{\frac1H\sum_{0\le r<H}u_r\,\lambda(P_{i,r})
                             \prod_{0\le s<r}\rho_{i+s}}^2
       =\frac1{H^2}\sum_{0\le r<H}|u_r|^2
                          +O\left((\log R/\ell)^2\right).
\]
In particular
\[
       \sup_{\alpha\in\R}\abs{\sum_{a=1}^{M}
              \epsilon_a e^{2\pi i\alpha a}}
                         \ll M\frac{\log\ell}{\ell}.
\]
\end{cor}

\begin{proof}
For $r<t$ the off-diagonal term has sign
$\epsilon_{i+r}\epsilon_{i+t}$ and a product of phases
or their conjugates between these endpoints.
The product is an observation at distance $t-r$ with
Lipschitz constant at most $R^2$, by telescoping the
differences of the factors. If necessary project the
individual tests to the closed unit disk, which preserves
their values on the sequence. Use \eqref{eq:double} with
$R^2$ in place of $R$, losing at most $O(H)$ positions
at the ends. The diagonal is exact. For the last estimate
take $R=\ell^2$, $H=\lfloor\ell^2\rfloor$, $u_r=1$ and
$\rho_i=e^{2\pi i\alpha}$. Writing $a$ for the starting
position, multiply each inner average by
$\epsilon_a e^{2\pi i\alpha a}$, sum over $a$ and use
Cauchy's inequality. The endpoints cost $O(H)$.
\end{proof}

%% file: moments.tex
\section{A second moment conditioned on finitely many primes}\label{sec:moments}

We turn to Theorems~\ref{th:low} and \ref{th:three}.
Use $D_k^\circ$ to mean $D_k$ or $D_k^*$ with the corresponding
choice of $J,H$. In the first case take $R=\ell$ in all
auxiliary estimates, increasing $C$ to cover $H$ if necessary.

For each split prime $p$ fix one of the two prime ideals
$\rp_p$ above it. Define phases by
$e^{i\theta_p(k)}=\xi_k(\rp_p)$.
On the product of the circles use independent uniform phases
$\theta_p$ with probability measure $\pr$. In products and
sums indexed by $p$ in this section and the next take only
$p\equiv1\bmod4$, unless stated otherwise. Define
\begin{align*}
 Z_p(\theta,t)&=1+2\sum_{j\ge1}
                f(p^j)\cos(j\theta)p^{-j(1/2+it)},\\
 b_p&=1+2\sum_{j\ge1} f(p^j)^2p^{-j},\qquad
 W_p(\theta,t)=|Z_p(\theta,t)|^2/b_p,\\
 w(t)&=\frac1{2\pi}\abs{\int_0^\infty V(u)u^{-1/2+it}\dd u}^2,
 \qquad M_y=\int_{\R} w(t)\prod_{p\le y}W_p(\theta_p,t)\dd t .
\end{align*}
The two terms in each cosine have inverse phases, reflecting
primitivity and conjugation. Mellin Plancherel gives
$\int w=1$, and $\E W_p=1$ by orthogonality. In particular
$\E M_y=1$.

\begin{prop}\label{prop:conditional}
For fixed $y$ and any continuous function $B$ of the phases
at primes up to $y$,
\begin{equation}\label{eq:conditional}
      \frac1{|J|}\sum_{k\in J}
              B(\theta(k))|D_k^\circ(X)|^2
                         \ \longrightarrow\ c_f\,\E[B M_y].
\end{equation}
Without the factor $|D_k^\circ|^2$ the limit is $\E B$.
\end{prop}

\begin{proof}
First suppose $V$ smooth and take a monomial
$\prod_{p\le y}e^{i m_p\theta_p}$. This gives a fixed
ideal $(d)$, using $\rp_p^{m_p}$ at positive exponents and
$\bar\rp_p^{-m_p}$ at negative ones.
Let $k_0$ be the centre of $J$'s defining interval,
$T=X/H$, and replace the average by the weights
$T^{-1}U((k-k_0)/T)$ with $U$ smooth and compactly supported.
Use $\widehat U(s)=\int U(v)e^{-isv}\dd v$.
After expanding the square take the representative
\[
  (d)\ra\bar\rb=(n+ih),\qquad
  \delta=\arg(n+ih)\in(-\pi/4,\pi/4].
\]
Poisson summation on the phase $e^{4ik\delta}$ gives
\begin{equation}\label{eq:kernel}
        e^{4ik_0\delta}\widehat U(-4T\delta)+O_M(T^{-M})
\end{equation}
for every fixed $M$, uniformly in the angle. Indeed the
other terms have frequencies $T(2\pi j-4\delta)$ for
$j\ne0$, of modulus at least $\pi |j|T$.
The total error is negligible since there are $O_V(X^2)$
pairs. In this calculation $n\asymp_d X$ and
$X|\delta|\asymp_d |h|$.

\subsect{Distinct directions}
Count the pairs by $dz\bar w=n+ih$ where $(z)=\ra$,
$(w)=\rb$, dividing by four for the simultaneous unit
choices. For each $h$ there are $O_{d,V}(X)$ pairs.
At fixed $w$ the column $dz$ lies on a line of spacing
$|w|\asymp\sqrt X$ in a disk of radius $O_d(\sqrt X)$.
The decay $(1+|h|/H)^{-M}$ in \eqref{eq:kernel} therefore
allows us, after the normalization $1/X$, to truncate at
$|h|\le R^{C+4}$ with an error tending to zero by choosing
$M$ large.

For the remaining $h\ne0$, write $a=n/X$, $b=Q(z)/X$.
Then
\[
    \delta=\atan(h/(Xa)),\qquad Q(w)/X=(a^2+(h/X)^2)/(D b),
                               \qquad D=Q(d).
\]
On a fixed positive compact set containing the support we
use the test
\[
   V(b)\,\overline{V((a^2+(h/X)^2)/(D b))}
             \,e^{4ik_0\delta}\widehat U(-4T\delta).
\]
Insert a fixed cutoff in $a$ if needed. Even after multiplying
by $(1+|h|/H)^2$ its modulus is bounded and its derivatives at
each fixed order are $R^{O(1)}$, since $|k_0|/X\le R^C$.
Theorem~\ref{th:det} with $Z=X$ and summation over $h$
give for the normalized contribution
\[
          \ll H(\log\ell/\ell)^2
            \quad\text{or}\quad \ll_A H R^{-A}
\]
by \eqref{eq:nocol} or \eqref{eq:twocol}, respectively.
Both are $o(1)$ in the stated ranges. For an interval
indicator $V$ the same conclusion for this argument holds
with $V$ smoothed at the two ends on scale $R^{-E}$,
since the derivatives still have the prescribed size.

\subsect{Coincident directions}
Here \eqref{eq:kernel} contributes $\int U$.
For each $\ra$ there is at most one possible primitive
$\rb$ since its direction is fixed modulo $\pi/2$.
The converse holds as well. Thus in this part we can
remove the conditions $G_*=1$ at cost $o(1)$ by the
density argument in Section~\ref{sec:directions}. We may
also remove the smoothing of an interval on this diagonal
using the disk count, before computing the limiting integral
with the original $V$. For the entire second moment the cost of smoothing
is controlled by \eqref{eq:ordinary}. The averaged squared
difference of the normalized sums on the support of the
frequency weight is
\[
                  O(H(R^{-E}+X^{-1/2}))=o(1)
\]
for $E>C+1$. Apply Cauchy's inequality after obtaining the
bounded second moment of the smoothed sum with a nonnegative
majorant for $|U|$ and $B=1$.

Equality of directions modulo $\pi/2$ means exactly that
the exponents at each split prime, counted with opposite
signs on the two orientations and including $(d)$, agree
on the two sides, and the valuations at $1+i$ have the
same parity. Indeed, after these cancellations the quotient
is generated by a rational number up to a unit. The converse
follows by unique factorization. Hence the coincident terms
give exactly the expectation of the same expansion on the
independent circles, with an additional independent uniform
sign representing $\xi_k((1+i))=(-1)^k$. Independence here
also follows directly by testing monomials. A product of
split-prime phases cannot cancel the extra sign in an
identity for all $k$, since the rational multiple of a unit
that this would require has even valuation at $1+i$.

Write each primitive ideal as $\mathfrak s\rr$ with
$\mathfrak s$ supported on split primes up to $y$ and $\rr$
prime to those primes. Integration over all remaining
variables, including the sign at two, forces the same
$\rr$ on the two sides. The primitive $\rr$ with weight
$f(\NN\rr)^2$ have density
\[
                    c_f\prod_{p\le y} b_p^{-1}
\]
per unit of norm. Indeed the area count divided by four
gives $\pi/4$, and imposing primitivity gives $1/\zeta(2)$
as a factor. At a split prime the two positive valuations
on the two possible sides give the local series
$1+2/(p-1)$, relative to avoiding the prime. Restricting
to squarefree norm replaces this by $1+2/p$. A primitive
ideal has no inert prime and has valuation at most one
at $1+i$. These computations at finitely many primes
suffice by the uniform upper bound $O(T'/a)$ for the
number of multiples of an ideal of norm $a\le T'$ up to
norm $T'$. A square in the norm requires divisibility by
one of at most three ideals of norm the prime square,
so the tails converge.

Let $\omega_\theta(\mathfrak s)$ be the product of the
chosen phases to their signed exponents. The normalized
sum over $\rr$ therefore gives, multiplied by this density,
\[
      \int_0^\infty\abs{\sum_{\mathfrak s}
           f(\NN\mathfrak s)\omega_\theta(\mathfrak s)
                               V(u\NN\mathfrak s)}^2\dd u .
\]
The limit is justified first for a finite sum. For each
$\mathfrak s$ its $L^2$ norm in the integral and in the
normalized discrete sum is $O_V((\NN\mathfrak s)^{-1/2})$,
summable over these ideals at fixed $y$. Mellin Plancherel
turns the integral into $\int w(t)\prod_{p\le y}|Z_p|^2\dd t$.
This proves the claimed limit times $\int U$.

For a nonnegative trigonometric polynomial $B$ bound the
interval from above and below by smooth frequency weights.
Take differences and use uniform approximation for general
$B$, with the bound just proved for $B=1$.
For the phases alone a nonconstant monomial has frequency
different from zero modulo $2\pi$ by unique factorization,
so the assertion follows from the geometric sum.
\end{proof}

%% file: martingale.tex
\section{Low moments of the conditional mean}\label{sec:martingale}

We finish with a qualitative probabilistic argument. The
product over primes in $M_y$ has independent factors of
mean one at each $t$. This makes $M_y$ a nonnegative
martingale as we reveal the phases in order of increasing
$p$. We claim that
\begin{equation}\label{eq:collapse}
                       \E M_y^q\to0\qquad(0<q<1).
\end{equation}
We include the proof since the two orientations at each
prime share the same random variable. Compare the random
Euler products in Leung \cite[Definition 1.1 and Theorem 1.1]{Leung}.
Here the prime coefficients have variance two on the split
primes and are zero on the inert primes. For the analogous
choice of a distinguished point in Gaussian multiplicative
chaos, see Powell \cite[Section 2.3.1]{Powell}.

\subsect{Changing the measure}
Choose $t$ with density $w$ and then, conditionally on $t$,
choose the phases independently with densities
$W_p(\theta,t)$ relative to uniform measure. Write
$\mathbb Q_*$ for this joint law and $\E_t,\Var_t$ for
its conditional expectation and variance. The marginal
density relative to $\pr$ on the phases up to $y$ is $M_y$.
Set
\[
           B_p(u)=\log W_p(\theta_p,u),\qquad
           S_y(u)=\sum_{p\le y} B_p(u).
\]
The factors are uniformly bounded above and away from zero.
Indeed, for $z=p^{-1/2-iu}$ the two formulas for $Z_p$ are
\[
   \frac{1-z^2}{1+2z\cos\theta_p+z^2}\quad(f=\lambda),
              \qquad 1-2z\cos\theta_p\quad(f=\mu),
\]
and $p\ge5$. Since
$W_p-1=-4p^{-1/2}\cos\theta_p\cos(t\log p)+O(p^{-1})$
at $t$ has uniform mean zero in $\theta_p$, expansion of
$W_p\log W_p$ and $W_p(\log W_p)^2$ gives
\[
 \E_t B_p(t)=\frac{4\cos^2(t\log p)}p+O(p^{-3/2}),\qquad
 \Var_t B_p(t)=\frac{8\cos^2(t\log p)}p+O(p^{-3/2}).
\]
For each $t\ne0$, summation gives $\log\log y+O_t(1)$
and $2\log\log y+O_t(1)$, respectively. Use the prime
number theorem in progressions modulo four with its classical
remainder and partial summation for the oscillatory part
$p^{-1-2it}$. The point $t=0$ has probability zero.

\subsect{A large value on a short interval}
Put $v_j=(j!)^4$ and $\log y_j=\exp(v_j)$. Under the
conditional law for each $t\ne0$, almost surely
\begin{equation}\label{eq:peak}
               S_{y_j}(t)\ge v_j+\tfrac12\sqrt{v_j}
                  \quad\text{for infinitely many }j.
\end{equation}
In fact the previous centred sum is $o(\sqrt{v_j})$
almost surely by Chebyshev's inequality and summability
of $v_{j-1}/v_j$. The new centred blocks are independent,
have variance asymptotic to $2v_j$ and have uniformly
bounded individual summands. By the Lindeberg central
limit theorem each exceeds $\sqrt{v_j}$ with probability
bounded below for large $j$. Borel--Cantelli proves
\eqref{eq:peak}.

At an arbitrary $u$, differentiating gives
\[
   B'_p(u)=4p^{-1/2}\cos\theta_p\,(\log p)\sin(u\log p)
                             +O((\log p)/p) .
\]
Under the law tilted at $t$ the expectation of $\cos\theta_p$
is $O(p^{-1/2})$. Hence $\E_t S'_y(u)\ll\log y$ in absolute
value and $\Var_t S'_y(u)\ll(\log y)^2$ by independence,
uniformly in $u,t$. For $h_j=j^{-3}/\log y_j$ the expected
total variation on $[t,t+h_j]$ is $O(j^{-3})$, so that
variation tends to zero almost surely. The function $w$ is
continuous and is positive at the chosen $t$ almost surely.
On the subsequence in \eqref{eq:peak} we obtain
\[
                M_{y_j}\gg_t j^{-3}\exp(\tfrac12\sqrt{v_j})
                                    \ \longrightarrow\ \infty .
\]

\subsect{Returning to the original law}
Fix $A>1$ and put $E_y=\{\max_{z\le y}M_z>A\}$.
The divergence along a subsequence shows
$\mathbb Q_*(E_y^c)\to0$. The martingale maximal inequality
gives $\pr(E_y)\le 1/A$. By H\"older's inequality on the
two pieces,
\[
                 \E M_y^q\le A^{q-1}+\mathbb Q_*(E_y^c)^q .
\]
Let $y$ and then $A$ tend to infinity. This proves
\eqref{eq:collapse}.

For each fixed $y$ the function $M_y$ of the phases is
continuous and positive on a compact torus.
Apply H\"older's inequality with factors
$(|D_k^\circ|^2M_y^{q-1})^q$ and $(M_y^q)^{1-q}$,
evaluating $M_y$ at $\theta(k)$.
Proposition~\ref{prop:conditional} gives
\[
 \limsup_{X\to\infty}\frac1{|J|}\sum_{k\in J}|D_k^\circ(X)|^{2q}
     \le(c_f\,\E M_y^q)^q(\E M_y^q)^{1-q}
      =c_f^q\,\E M_y^q .
\]
Now use \eqref{eq:collapse}. For $q=1$ the result follows
from \eqref{eq:conditional} with $B=1$. This proves
Theorems~\ref{th:low} and \ref{th:three}.

%% file: references.tex
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical arguments, writing, literature searches, internal
reviews and finite diagnostic checks. These are proposed proofs.
No part is claimed to have been verified and understood by a human.
The arguments have not been formally verified in Lean.